\documentclass{amsart}
\usepackage{amsmath,amssymb,booktabs,microtype,tikz}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\DeclareMathOperator{\conv}{conv}

\title[Four-cycle cuts and tetrahedralizations]{Four-cycle cuts and Hamiltonian
tetrahedralizations of convex three-polytopes}
\author{Nazeeh Abdul-Hadi}
\date{December 24, 2026}

\begin{document}
\begin{abstract}
We prove that every convex three-polytope with at most $21$ vertices
has a tetrahedralization on its vertices whose face-adjacency graph
has a Hamiltonian path. The proof is computer assisted and allows
arbitrary coplanarities. We also prove a marked version for insertion
at a triangular section. The latter applies to pieces of unbounded
order. We split a triangulated sphere along four-cycles and prescribe
either one or two paths at each cut. A two-coloring specifies the
paths up to local changes of tetrahedra. Bounds on the angles that
can obstruct these changes give certificates valid for every
realization. We give a separate proof for pieces with at most six
triangular faces, without a bound on the number of quadrangles.
For an unmarked polytope we also allow the cone vertex to depend
on which edges of the triangulated boundary are facet diagonals.
\end{abstract}
\maketitle

\section{Introduction}

A tetrahedralization of a convex three-polytope $P$ is a finite
collection of tetrahedra of positive volume with union $P$.
Two distinct tetrahedra must intersect in the convex hull of their
common vertices, with the empty hull allowed. We require all
vertices to be vertices of $P$. In the dual graph two tetrahedra
are adjacent if they have a common triangular face. We call a
Hamiltonian path in this graph a \emph{traversal}. A list of one
tetrahedron qualifies. The Open Problems Project asks in
Problem~29~\cite{topp} whether every $P$ has a tetrahedralization
with a traversal.

\begin{theorem}\label{finite}
Every convex three-polytope on at most $21$ vertices admits a
traversal.
\end{theorem}

In particular, no restriction on the number, size or arrangement
of the nonsimplicial facets is needed. We work with the given
coordinates.

\subsection{Prescribing the two ends}
A triangle on the boundary is a \emph{mark} if it is required to
be a face of an end tetrahedron. With two marks we require one at
each end. We write $pF=\conv(\{p\}\cup F)$ for the cone on $F$.
We say that $p$ is \emph{stacked} on a triangular facet $F$ of
a three-polytope $Q$ if $p$ is strictly beyond $F$ and strictly
inside the supporting halfspaces of all the other facets.
The new solid is $Q\cup pF$.

\begin{theorem}\label{marked}
Let $p$ be stacked on a triangular facet $F$ of $Q$. If $Q$ has
at most $21$ vertices, then $Q\cup pF$ has a traversal with any
two distinct lateral faces of $pF$ as marks.
\end{theorem}

The extra vertex $p$ in Theorem~\ref{marked} will be an existing
vertex in the application. The following consequence has no
bound on the total number of vertices. A \emph{true edge} is an
edge of the polytope itself.

\begin{corollary}\label{grow}
Suppose a plane cuts $P$ along a triangular section $F$ with all
three sides true edges. If one half has a traversal and the other
has at most $21$ vertices, the traversal extends to $P$ by replacing
a single tetrahedron by an interval in the new traversal. This
operation may be repeated at any number of such sections, provided
each intermediate union is convex and each join satisfies the
section hypothesis.
\end{corollary}

The first half may, for example, be simple or have all its
vertices on two planes, by the constructions in~\cite{notes}.
These constructions use respectively a choice of two rim edges
and a coordinated order on two polygonal parts. Here a visit
in the middle of an existing traversal dictates both contacts.
The eight-vertex example of~\cite{notes} explains the difficulty.
There the tetrahedron at the cut uses two of its lateral faces.
Joining a particular path and cycle at the section leaves a
three-way branch. Even the usual two-to-three flip across the
section leaves four components on deleting two tetrahedra.
One must control how the path enters and leaves the replacement.

We give a sufficient condition for the marked result that can
hold even when $Q$ is arbitrarily large. Suppose the boundary
of $Q$ has a triangulation on its vertices with no nonfacial
three-cycle. Split this sphere along four-cycles, as in
Section~\ref{pieces}. A piece has $h$ vertices, $t$ triangular
faces and $s$ four-sided faces. Its \emph{augmented order} is
$h+s$. We count the four-sided faces created by the cuts, even
if several of them have corners in common.

\begin{theorem}\label{pieces-main}
In Theorem~\ref{marked} one may replace the size hypothesis by
the existence of such a triangulation and splitting in which
each final piece satisfies at least one of the two inequalities
\[
                     h+s\le 21,\qquad t\le 6.
\]
In Corollary~\ref{grow} the same alternative applies to the
half being attached.
\end{theorem}

There is also a sparsity condition in Theorem~\ref{sparse}.
The proof for $t\le6$ and the sparsity condition are independent
of the enumeration. To use the marked theorem the triangle
$F$ must be an actual facet. A point beyond one triangle of a
triangulated polygon can see the rest of the polygon as well.

\subsection{Prior work}
Arkin, Held, Mitchell and Skiena~\cite{arkin} studied Hamiltonian
triangulations in connection with rendering. Joining one vertex
to the opposite surface can fail at every vertex
\cite{chin,esc}. Escalona, Fabila-Monroy and Urrutia~\cite{esc}
give a construction allowing Steiner points and a result without
them for at most twenty hull vertices in general position.
The maximum-degree-four result of~\cite{noncofacial} allows
arbitrary polygonal facets. Earlier finite investigations in
\cite{catalogue} give bounds of $16$ without facet restrictions,
$28$ with at most one polygonal facet of size greater than three,
and $29$ in the simplicial case. Our aim here is to account for
all the possible coplanarities in one calculation.

The marked formulation and its use in gluing are developed in
\cite{marked,parallel}. We use the unmarked degree-three
reinsertion of~\cite[Theorem~1]{deletion}, also recorded in
\cite{catalogue}, and give the additional arguments needed when
marks are present. The forest test for a cone in~\cite{notes}
is related to the classical equivalence between a Hamiltonian
cycle in a cubic plane graph and a partition of its dual into
two induced trees. For the relaxation to two induced graphs in
which every cycle is a triangle, see Thomassen~\cite{thomassen}
and Knauer, Rambaud and Ueckerdt~\cite{knauer}. For our purposes
the locations of the monochromatic triangles matter. Each must
admit a geometric repair, and the repairs have to coexist with
the required turns.

\subsection{Method}
We retain a four-sided opening as a face in a plane map. A path
can enter the corresponding disk once or twice. In the latter
case there are two noncrossing pairings, and confusing them can
close a circuit prematurely. Section~\ref{routing} proves a test
for all eight requests on the four sides. At an opening with a
prescribed coloring, Section~\ref{few} gives a relative form of
a critical graph bound for vertex arboricity. We then reduce the
two existence statements to finite tests. One test is local to
a final piece. The second allows the apex of a cone to change
when the polytope has no prescribed ends. The distinction is
needed for the treatment of polygonal facets.

\section{Geometry at a section and in a cone}\label{geometry}

We also write a list of vertex labels for its convex hull. A
facet of a three-polytope is always two-dimensional.

\subsection{True triangular sections}
A nonfacial three-cycle of true edges cuts a three-polytope into
two three-polytopes. In its plane the supports exposing the three
edges restrict to the three halfplanes defining the triangle.
Thus the section is exactly the triangle. Its relative interior
is interior to the solid, since otherwise a supporting plane
would contain the whole triangle and the cycle would be facial.
No facet crosses the plane. A crossing would put a point of the
relative interior of the facet on the boundary of the section,
contrary to exposure of its sides. Consequently the halves
have just the old vertices on their respective sides, with the
three common vertices counted in both. The triangle is a new
facet of each half. All edges of both halves remain true edges
of the whole.

\begin{lemma}\label{splice}
Let $H,Q$ be the halves at such a section $F$. Let $pF$ be the
unique tetrahedron on $F$ in a traversal of $H$. Then $p$ is
stacked on $F$ in $Q$. Mark the lateral faces of $pF$ used
by the traversal for its predecessor and successor, if present.
A prescribed end face on $pF$ other than $F$ can also be
retained as a mark at that end. Complete these requirements to
two distinct marks if necessary. A traversal of $Q\cup pF$
with those marks can replace $pF$ in the old list.
\end{lemma}

\begin{proof}
For every vertex $z$ of $Q$ off $F$, the segment $pz$ crosses
the relative interior of $F$. A hit on its boundary would put
$p,z$ in an exposed side. Every segment from $p$ to a point of
$Q$ intersects $F$, so $W=Q\cup pF$ is convex. Moreover, $p$
is strictly inside every other facet support of $Q$. If it
were on or beyond such a support, joining it to a vertex
$z$ of that facet off $F$ would contradict strictness at the
crossing. Hence the facets of $W$ through $p$ are exactly
the three lateral triangles.

Now $W\cap H=pF$. A retained old tetrahedron $U$ meets $pF$
in a common face $J$ other than $F$. Each nonempty such $J$ is
a subface of a lateral triangle, hence exposed on $W$. For any
new tetrahedron $V$ we have $U\cap V=J\cap V$. Exposure makes
the latter intersection the convex hull of the vertices of $V$
in $J$. These are precisely the common vertices, since every
vertex in use is extreme. The empty intersection is immediate.
This proves conformity. The two marks supply the adjacencies
or end requirements after reversing the new path if necessary.
This is the section substitution of~\cite[Proposition~6.4]{parallel}.
\end{proof}

\subsection{Projection}
Let $p$ be a vertex of a convex three-polytope. Triangulate all
facets missing $p$ with their own vertices. We call this the
\emph{far surface}. Project centrally from $p$ to a plane
strictly separating $p$ from all other vertices. The projection
is a straight triangulated disk with convex boundary, possibly
with straight angles. In fact, a ray from $p$ entering the solid,
even along the boundary, ends on a facet missing $p$. The
support inequalities through $p$ cannot bound its length, and
a tight inequality at a facet missing $p$ gives the last point.
The projection is therefore one-to-one on the far surface.
It fills the plane section of the tangent cone, and the cones
on the triangles form a tetrahedralization. Two such tetrahedra
are adjacent precisely when the triangles share a side.

For a subdisk and one of its boundary sides $ab$, the
\emph{port} on $ab$ is the triangle $pab$. We allow changes
to the tetrahedralization inside the cones over the subdisk,
preserving the ports. Such changes will keep the whole
interface with the rest of the cone. In particular, a diagonal
change in the far surface will always be internal to a union of
two triangles in one genuine facet. An outside cell cannot
touch the relative interior of the changed diagonal. In the
original triangulation the two triangles fill a neighborhood
of that interior in the far surface.

\begin{lemma}\label{repair}
Suppose the triangles $abc,abd$ of the far surface project to
a strictly convex quadrilateral with diagonal $ab$. Their two
cones can be replaced by a path using the same region and
joining the two ports $pac,pbc$ of the first triangle.
All four ports on the boundary of the pair are preserved.
\end{lemma}

\begin{proof}
The projected diagonals intersect in their relative interiors.
In space, $cd$ therefore hits $pab$ on the ray through a
relative interior point of $ab$, at or before that point by
the last-point property. If $ab$ is a true edge, its exposure
excludes a hit on $ab$. The segment thus pierces the triangle
$pab$ in its relative interior. The two cells form a triangular
bipyramid. Subdividing around $cd$ gives the order
\[
                         pacd,\quad abcd,\quad pbcd.
\]
If $ab$ is a facet diagonal, the four base vertices form a
convex quadrilateral in its supporting plane. The two cells
$pacd,pbcd$ suffice by switching its diagonal.
\end{proof}

The following small case is useful even for an opening whose
projected boundary is nonconvex. We recall the argument of
\cite[Lemma~4.1]{noncofacial}.

\begin{lemma}\label{fourstar}
Suppose a subdisk consists of the four sectors of an interior
site $x$, with link $a,b,c,d$ in cyclic order. The region of
their cones admits a traversal between any two distinct ports.
It also admits two disjoint paths covering its tetrahedra for
either noncrossing pairing of the four ports.
\end{lemma}

\begin{proof}
The four original cells form a cycle. This gives adjacent ends
and both two-path orders. For opposite ends choose a diagonal of
the projected link which divides it into two positive triangles.
Such a diagonal exists also at a reflex or straight corner, by
joining that corner to its opposite. Call the diagonal $ac$.

If the projection of $x$ is on it, $ac$ in space crosses $px$
strictly. Indeed, $x$ is last on the ray and is extreme. The
four points $p,a,x,c$ form a plane quadrilateral. The cones
from $b$ and $d$ on it can both use diagonal $ac$ in place of
$px$. The two cells $pabc,pacd$ are adjacent in the new
four-cycle and own the two opposite ports in question.

Otherwise the projected $x$ is in one of the triangles, say
$acd$. The segment from $x$ to $b$ crosses the diagonal in
projection, since the open spoke is in the interior of the
link disk. Apply the exchange in Lemma~\ref{repair} across $xb$.
The resulting pair or triple is a clique in the dual. Begin
with the cell $pabc$, which owns one of the requested ports,
and finish this clique at $pxac$, which touches both unchanged
cells. Order these last two to finish at the other port.
\end{proof}

\section{Splitting along four-cycles}\label{pieces}

A \emph{prime sphere} here is a simple triangulation of the
sphere on at least six vertices with every three-cycle facial.
Equivalently it is a four-connected plane triangulation. We call
vertices of a map \emph{sites}. In a projected disk, a site of
the original map retains its position throughout the construction.

A cycle has two \emph{shores}, the sets of sites strictly on
its two sides. Call the cycle separating when both shores are
nonempty. Cut a prime sphere $T$ along a separating four-cycle.
On each side keep the cycle and fill the other side by an empty
quadrangular face. Repeat in the resulting maps, using only
the edges present. Each cut strictly decreases the number of
sites in both maps. A piece is \emph{final} when no further
cut is possible.

This gives a tree of final pieces. In fact a cut replaces a node
by two joined nodes and distributes its earlier quadrangles
according to their side of the cut. A quadrangular face stands
for a disk made of original triangles, obtained by expanding
the tree in that direction. Its boundary need not be a plane
quadrilateral in space. The interiors of the disks represented
by distinct quadrangles of the same piece are disjoint. Every
original triangle occurs in just one piece.

\begin{lemma}\label{form}
Each piece is simple, every three-cycle is facial and every
quadrangle is chordless. If a final piece $H$ has $h\ge6$
sites, add one new site at each quadrangle, joining it to the
four corners. The resulting sphere $T_H$ has the following
properties.
\begin{enumerate}
\item It is prime. Every chordless four-cycle has a shore
consisting of one site.
\item The degree-four sites are precisely the new sites. No two
are adjacent.
\item The order $n=h+s$ of $T_H$ lies between $9$ and
$|V(T)|$. At any old site, its degree in $T$ is at least
its degree in $T_H$.
\end{enumerate}
\end{lemma}

\begin{proof}
Cuts remove submaps. A three-cycle retained from $T$ keeps
its triangular face. A separating four-cycle at any step
separates in $T$ as well. A chord in $T$ would give two facial
three-cycles filling one side, an impossibility. This proves
the first assertions, including chordlessness even in the
original map.

No two sites of $H$ have three common neighbors. An embedded
$K_{2,3}$ has three four-sided faces, each with the fifth site
on the other side of its cycle. Any sixth site would give a
separating four-cycle. In particular the opposite corners
$a,c$ of a quadrangle $abcd$ have just $b,d$ as common
neighbors.

A new site cannot lie on a chordless four-cycle of $T_H$.
The two corners next to it on such a cycle would be opposite
in its quadrangle. An old fourth site is excluded by the
common-neighbor observation and the edges to the new site.
A new fourth site would require another quadrangle on the
same opposite pair, necessarily bounded by the same four
edges. This would leave only four old sites. Any chordless
four-cycle on old sites has an empty shore in $H$, which
must be a quadrangular face. Filling it adds one site.
All three-cycles are facial by chordlessness of the
quadrangles and the corresponding property of $H$.

A degree-three site in a simple triangulated sphere of this
size would have a nonfacial triangle as link. The link of a
degree-four site is chordless for the same reason. An old
degree-four site in $T_H$ could not have a new neighbor by
the four-cycle result just proved. But then its link in $H$
separates it from at least one more old site, again impossible.
This proves (2). The degree sum gives $6n-12\ge4n+h$, so
$n\ge9$. Each new site replaces a disk with at least one
interior site. Each corner has an interior neighbor there,
since the boundary has no chord in $T$. Counting these
neighbors separately for the different disks proves (3).
\end{proof}

We use the same operation starting from a triangulated disk
on a chordless four-cycle with at least one interior site,
capping the outside by a quadrangle. This case follows by
completing the disk first with a four-sector star on the
outside, assuming all three-cycles in the disk are facial.
The added site counts as one in the bound on the augmented
orders. In particular one can use the order of the original
sphere when the disk is one side of a cut. None of the added
sites is used as a vertex of a tetrahedron.

\subsection{Requests at an opening}
Choose a face $R$ of a piece and remove its interior. At a
triangular opening choose any two distinct sides, requiring a
traversal with those ports as marks. At a quadrangular opening
$abcd$ there are six such choices. We also allow both ways of
using the four ports in two visits without crossing. Numbering
the sides $ab,bc,cd,da$ by $0,1,2,3$, respectively, these are
\[
                     01\mid23\qquad\text{and}\qquad 03\mid12.
\]
For instance $01\mid23$ requires a path between the ports on
sides $0,1$ and a second path between those on $2,3$. The
paths must be vertex-disjoint in the dual and together cover
all the cells. A visit may consist of one tetrahedron owning
both ports. All ports are kept, whether used or not.

In the geometric application the expanded disk with $R$
removed is part of a projected far surface. Its ordinary
triangles have their actual cones, and each quadrangle other
than $R$ stands for a smaller disk. We adopt the following
inductive convention. Whenever a piece is tested at $R$, all
other quadrangles can fulfill all eight requests by the
corresponding smaller disks. A triangular opening will occur
only with a triangular outer rim. A four-sided opening can be
the boundary of an arbitrary subdisk and can have a straight
or reflex corner.

\begin{lemma}\label{small}
With this convention every final piece on five sites fulfills
all its requests.
\end{lemma}

\begin{proof}
There must be a quadrangle. A simple triangulation on five
sites has a vertex of degree three with a separating link.
The fifth site beyond a quadrangular face has two, three
or four neighbors on its rim, since the faces have simple
boundaries and the rim has no chord. If it has two neighbors
they must be opposite. The three possibilities are
$K_{2,3}$, that graph with an edge joining two sites of the
part of size three, and a square pyramid.

For the square pyramid opened at the square, apply
Lemma~\ref{fourstar}. Opening a triangle leaves three triangles
in a chain and a quadrangle adjacent to each. The ports are at
the two ends of the chain and at the quadrangle. To use both
chain ends, replace one link in the chain by a visit through
the quadrangle. For the other pairs,
start at the desired end and follow the chain to the quadrangle.

In the other two maps, opening a quadrangle leaves two regions
sharing a two-edge path. One region is a quadrangle with all
eight requests. The other is either another such quadrangle
or two triangles sharing an edge. Name the outer sides in order
$A,B,C,D$, with $A,B$ at the second region. Call the shared
links $M,L$ at the $DA,BC$ ends, respectively. In the split
region one triangle has $A,M$, the other $B,L$. For ends $A,B$
use the two links and a visit joining them across the first
region. For ends $C,D$ use the pairs $C,L$ and $D,M$ in the
first region, with a return from $L$ to $M$ through the second.
For one end in each, use a single link, taking the one opposite
the end in the split region. The double requests are obtained
either by separate visits from $A$ to $B$ and $C$ to $D$, or
by joining $A$ to $D$ via $M$ and $B$ to $C$ via $L$.
An unsplit quadrangle can make all the same visits. Finally,
opening a triangle in the map with the added edge leaves two
quadrangles and the other triangle. They are pairwise adjacent
and each has one port, so any two may be the ends.
\end{proof}

\section{Coloring, ordering and repairing a disk}\label{routing}

In a piece $H$ color the sites red and blue. An edge is
\emph{mixed} if its ends have different colors. The mixed sides
of the opening $R$ must be exactly the requested sides.
For a double request temporarily divide $R$ into two triangles.
Use $bd$ for $01\mid23$ and $ac$ for $03\mid12$. This is a
topological edge inside the removed face and has no geometric
role. Its ends have the same color.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.89,every node/.style={font=\small}]
\foreach \x in {0,5.5}{
\begin{scope}[xshift=\x cm]
\coordinate (a) at (-1.25,1.25);
\coordinate (b) at (1.25,1.25);
\coordinate (c) at (1.25,-1.25);
\coordinate (d) at (-1.25,-1.25);
\draw (a)--node[above] {$0$} (b)--node[right] {$1$}
 (c)--node[below] {$2$} (d)--node[left] {$3$} cycle;
\foreach \i/\pos in {a/above left,b/above right,c/below right,d/below left}
 \node[\pos] at (\i) {$\i$};
\end{scope}}
\draw[dashed] (1.25,1.25)--(-1.25,-1.25);
\draw[thick] (0,1.25) .. controls (0,.5) and (-.5,0) .. (-1.25,0);
\draw[thick] (0,-1.25) .. controls (0,-.5) and (.5,0) .. (1.25,0);
\begin{scope}[xshift=5.5cm]
\draw[dashed] (-1.25,1.25)--(1.25,-1.25);
\draw[thick] (0,1.25) .. controls (0,.5) and (.5,0) .. (1.25,0);
\draw[thick] (0,-1.25) .. controls (0,-.5) and (-.5,0) .. (-1.25,0);
\end{scope}
\end{tikzpicture}
\caption{The artificial connections inside the opening. On
the left the dashed edge $bd$ forces $03\mid12$ inside, leaving
$01\mid23$ outside in a single circuit. On the right the roles
are reversed.}
\label{pair-figure}
\end{figure}

\begin{definition}\label{witness}
Take the dual edges across the mixed sides, including the
incidences at the opening. Call the resulting graph the
\emph{mixed dual}. A coloring is a \emph{witness} for a request
if it has the required changes at $R$ and satisfies the following
conditions, after the temporary division when required.
\begin{enumerate}
\item The isolated faces form a set $M$ of ordinary triangles
outside $R$, no two sharing a side. We call them omissions.
\item All faces of positive degree are connected in the mixed
dual.
\end{enumerate}
\end{definition}

\begin{lemma}\label{rank}
Let $L$ consist of the sites and all monochromatic edges.
If $L$ is a forest, the coloring with the required rim changes
is a witness without omissions. More generally, if the isolated
faces satisfy (1) and $L$ has cycle rank $|M|$, condition (2)
holds. In both statements include the temporary diagonal in
$L$ for a double request.
\end{lemma}

\begin{proof}
The components of the mixed dual, including its isolated nodes,
are the regions of the sphere minus $L$. One may pass between
face interiors precisely across the mixed edges. Conversely,
an arc in the complement can be drawn avoiding vertices and
crossing edges transversely. By Euler's formula the number of
regions is one plus the cycle rank $|E(L)|-|V(L)|+c(L)$,
where $c(L)$ counts components. A forest has no monochromatic
face boundary. The assertions follow.
\end{proof}

In particular, for an alternating opening $abcd$, adding $bd$
to a forest is allowed if $b,d$ are in distinct components.
For $ac$ the corresponding pair is $a,c$.

\begin{lemma}\label{lift}
A witness fulfills its request provided each omission has a
side shared with an ordinary triangle other than $R$ such that
their projected union is strictly convex.
\end{lemma}

\begin{proof}
The nonisolated nodes have degree two or four. Pair adjacent
ends at each degree-four node, leaving the unique transition
at nodes of degree two. The resulting circuits can be joined
into one. Indeed, if there are several, two of them must meet
at a node of degree four by connectedness. Switching to the
other noncrossing pairing there joins these circuits. This
step may be iterated.

At a two-port opening remove its visit to get the desired
ends. In the double case with $bd$, the two artificial triangles
give the inside pairs $03$ and $12$. Removing them from one
circuit gives the two outside visits. They cannot cross because
all transitions can be drawn disjointly in small disks around
the nodes. They cannot have the inside pairing, since that
would have given two circuits. Thus they join $01$ and $23$,
as required. The other choice is symmetric
(Figure~\ref{pair-figure}).

Replace the one or two visits to each remaining quadrangle
by the paths supplied there. At an ordinary triangle we use
its cone. A chosen neighbor of an omission is mixed. Its two
sides other than the common side are therefore mixed. Its
visit, possibly with one or two end contacts, can be replaced by
Lemma~\ref{repair}. No two omissions can use the same neighbor,
since it has only one monochromatic side. No neighbor is itself
omitted. The replacements consequently use disjoint sets of
original tetrahedra. All common ports are preserved, so the
result is a face-to-face tetrahedralization of the required
region with the prescribed visits.
\end{proof}

\subsection{Certificates independent of the drawing}
Fix $h\ge6$ and a request at $R$. For each ordinary triangle
$f$ other than $R$ let $E(f)$ consist of its sides across
which the face is another ordinary triangle other than $R$.
For a collection $\mathcal W$ of witnesses a set $B$ of
triangles \emph{blocks} the collection if $B$ meets every
omission set. Put
\[
                         E_B=\bigcup_{f\in B}E(f).
\]
Only omissions of witnesses in $\mathcal W$ need be considered
as elements of $B$.

\begin{definition}\label{charge}
A charge assigns each edge of $E_B$ to one of its ends.
An assignment is admissible under the following rules.
\begin{enumerate}
\item Each site outside $R$ can receive edges. For a
quadrangular opening one may also name any one of its corners
as eligible. Other rim sites are ineligible.
\item A site receives at most two edges. If two, they bound
a common ordinary triangle other than $R$ at that site.
\end{enumerate}
We say that the request \emph{passes} if some collection
$\mathcal W$ has no blocking set with an admissible charge,
for any choice allowed in (1).
\end{definition}

A single witness without omissions suffices, since the empty
omission set cannot be hit. With several witnesses, a failure
of a particular geometric exchange may be overcome by using
a different coloring.

\begin{proposition}\label{angle}
A request that passes is realizable in every projected disk
of the stated kind.
\end{proposition}

\begin{proof}
If Lemma~\ref{lift} does not apply to any witness in the
collection, choose in each an omission with no strictly convex
union on any of its sides in $E(f)$. These choices give a
blocking set $B$. At every side of $E_B$ the union of its two
projected triangles has an angle at least $\pi$ at an end of
the side. Charge it to this end.

A triangular opening has strictly convex corners. On a simple
quadrangular boundary at most one corner can have angle at
least $\pi$. At any interior site there are at least five
positive sectors around the site in the original disk by
Lemma~\ref{form}. Indeed such a site is off the opening, so
its entire star is present there. Each charged spoke uses
its two adjacent sectors, whose angles sum to at least $\pi$.
Two disjoint pairs are impossible because there would be a
positive sector left over. At a boundary site the same
conclusion follows from the total angle being less than
$2\pi$. In a chain of any length or a cycle of length at least
five, a family of pairwise intersecting consecutive pairs has
at most two members, and two such pairs share a sector. This
sector must be an ordinary triangle other than $R$, since
all sides tested in $E_B$ have ordinary triangles on both
sides. The charges are admissible, a contradiction.
\end{proof}

\begin{lemma}\label{induced}
Let $A$ be any set of sides between pairs of ordinary
triangles other than the opening, in a final piece on at
least six sites. Suppose each side in $A$ borders two triangles whose
union fails strict convexity. On any set of $v\ge2$ sites, $A$ induces
at most $2v-3$ sides.
\end{lemma}

\begin{proof}
Charge the sides geometrically as in Proposition~\ref{angle}.
It is enough to prove the bound at minimum degree three.
Indeed, deleting a site of degree at most two and putting it
back preserves the inequality, starting at two sites.

At minimum degree three the projected sites under consideration
are noncollinear, since the straight edges have disjoint
relative interiors and contain no third site. Take a vertex
of their convex hull. It can receive at most one of the sides
under consideration. To see this, suppose two are charged there.
They are consecutive spokes by the angle argument. Orient and
measure angles so that their rays have arguments $0,\theta$,
where $0<\theta<\pi$, with their common sector between them.
The preceding ray has argument at most $\theta-\pi$ and the
following ray has argument at least $\pi$. Both rays exist
even at a boundary corner, since each charged side has two
incident triangles. Every remaining spoke thus has argument
in $[\pi,\pi+\theta]$ modulo $2\pi$. No such ray can lie in
one open halfplane through the site with both charged rays.
This contradicts extremality since a third incident side of
the induced graph exists. There are at least three hull
vertices. The two-charge bound at every other site proves
the inequality.
\end{proof}

\begin{proposition}\label{disk}
Suppose each final piece with at least six sites passes at
all its openings. Then every two marks at a triangular opening
of the whole sphere are realizable in the stacked construction.
For a disk with an outside quadrangle as in
Section~\ref{pieces}, every one of its eight requests is
realizable under the analogous hypothesis.
\end{proposition}

\begin{proof}
Root the tree at the piece containing the opening. Every
other piece is opened at the quadrangle towards its parent.
The initial disk on that side of the cut supplies the actual
geometry. Use Lemma~\ref{small} and Proposition~\ref{angle}
from the leaves to the root. All pieces have at least five
sites, since each retained shore at a cut is nonempty.
\end{proof}

\section{A relative coloring bound}\label{few}

In this section $H$ is a final piece on $h\ge6$ sites.
Write $r$ for the length of the opening $R$. For a nonempty
connected set $U$ of sites outside $R$, put
\[
 u=|U|,\qquad e=|E(H[U])|,\qquad q=|E(U,V(R))|.
\]
The last quantity counts edges to the rim. We seek a forest
for each request, with no geometric repairs.

\begin{theorem}\label{sparse}
Every request at $R$ has a witness without omissions if
\begin{equation}\label{density}
                 12e+7q\le25u+2
\end{equation}
for every such $U$. The same conclusion holds if the total
number $t$ of triangular faces of $H$ is at most six.
\end{theorem}

For comparison, the coefficient $25/12$ occurs in the edge
bound for simple critical graphs for DP vertex arboricity
with parameter three in~\cite[Theorem~1.7]{bkx}. Here there
is a prescribed rim and a separate coefficient for edges to
it. We use the hard-pair theorem of Schweser and Stiebitz
\cite[Theorem~2]{ss}.

\subsection{A minimal obstruction}
Prescribe a mixed coloring of $R$ realizing the request, using
alternating colors for either double request. No site off $R$
has more than two neighbors on $R$. For a triangular rim this
follows from the absence of a $K_4$, since every three-cycle
of $T_H$ is facial and $T_H$ has more than four sites. For a
quadrangular rim the opposite corners have only their two
common neighbors on the rim.

For each other site $v$ and color $i$ put
\[
      f_i(v)=2-|\{w\in V(R):vw\in E(H),\ w\text{ has color }i\}|.
\]
An $f$-partition assigns each such $v$ one of the two colors,
so that every nonempty induced subgraph in color $i$ has a
vertex $v$ of degree less than $f_i(v)$ in that subgraph.
Delete vertices of these degrees within the two colors.
In reverse order, starting from the rim, each site has at
most one earlier neighbor of its color. The resulting graph
of monochromatic edges is a forest and joins no two components
of the same rim color. For an alternating rim we may therefore
add either prescribed diagonal. Lemma~\ref{rank} applies.

\begin{lemma}\label{critical}
If there is no $f$-partition, there is a set $U$ as above
and a nonnegative integer $k$ satisfying
\begin{align}
            2e+q&=4u+k,                       \label{excess}\\
            u+3&\le6k+q,                     \label{low}\\
            8-2r+k+q&\le t.                  \label{faces}
\end{align}
Each vertex of $U$ has degree at least four counting its
neighbors in $U$ and on the rim. Those with degree exactly
four induce a graph whose blocks with edges are single edges
or cycles. Equality in~\eqref{faces} implies
$V(H)=U\cup V(R)$.
\end{lemma}

\begin{proof}
Take an inclusion-minimal nonempty induced obstruction $U$
for these fixed demands. It is connected. Each site has degree
in $U$ at least $f_1(v)+f_2(v)$, since otherwise it can be
inserted last in a partition of the remaining sites. This gives
the degree assertion, hence~\eqref{excess} by summing the
excesses. Call the sites of combined degree four low and the
others high. Write $\ell,m$ for their numbers, so $m\le k$.

Take a component $C$ of the low sites and partition $U-C$ by
minimality. Decrease $f_i(v)$ on $C$ by the number of neighbors
of color $i$ in $U-C$, truncating at zero. The new demands
sum to at least the degree in $C$. A partition for them would
extend the partition of $U-C$ by inserting the sites of $C$
last. The cited hard-pair theorem therefore applies to $C$.
We recall the needed implications of its classification.
On a simple graph a hard pair is built by merging at cut
vertices, adding the nonnegative demands there. Its basic
blocks have either the entire degree in a single coordinate,
the clique form, or the odd cycle form. All local demands
are at most two. A block of the first kind thus has maximum
degree two, and a clique has size at most three by exclusion
of $K_4$. This gives the stated block structure, with isolated
sites allowed.

If $\ell>0$, the low sites span at most $3(\ell-1)/2$ edges.
Indeed, each additional block contributes at most three edges
per two new sites, or one edge per new site for a bridge.
Thus at least $4\ell-3(\ell-1)=\ell+3$ incidences go to high
sites or the rim. There are at most $4m+k+q$ available, so
\[
                      u+3\le5m+k+q\le6k+q.
\]
If $\ell=0$ then $1\le u=m\le k$, which also gives~\eqref{low}.

Let $K=H[U\cup V(R)]$ have $c$ components. It has $u+r$
sites and $e+q+r$ edges. Every site has degree at least two.
All triangular faces of $K$ are faces of $H$ since no three-cycle
separates in $H$ and $K$ has more than three sites.
Counting all boundary walks in the length of a face and writing
$F_K$ for the number of faces, we get
\[
 t\ge 4F_K-2|E(K)|=8-2r+k+q+4(c-1).
\]
Indeed a triangular face contributes one to the first
difference and all other faces contribute at most zero.
Equality in~\eqref{faces} requires a connected $K$ with all
faces of length three or four. They have simple boundaries,
since a nonsimple closed walk of length four in a simple
graph has an immediate reversal, impossible on a facial walk
at minimum degree two. An omitted site of $H$ would lie on
an empty shore of one of these short cycles in $K$, with
another site on its opposite shore. This would give a
separating cycle in $H$. Here $u\ge3$, since each site of $U$
has at least two neighbors in $U$.
\end{proof}

By~\eqref{excess} and~\eqref{low} an obstruction has
\[
                    12e+7q=24u+6k+q\ge25u+3.
\]
This proves the first assertion of Theorem~\ref{sparse}.

\subsection{Six or fewer triangles}

\begin{proof}[Proof of the second assertion of Theorem~\ref{sparse}]
Suppose $t\le6$ and take the obstruction of
Lemma~\ref{critical}. If $k=0$, then
$6\le u+3\le q\le6$. Thus $u=3$, $r=4$, $q=t=6$ and
$H=K$. This gives $h=7$ and two quadrangles by Euler's
formula. The sum of the degrees of the old sites in $T_H$
would be $3t+8s=34<5h$, contradicting Lemma~\ref{form}.

Suppose $k>0$. If $H[U]$ were outerplanar, $e\le2u-3$
would imply $q\ge6+k$, contradicting~\eqref{faces}.
The face of $H[U]$ towards the rim has boundary length
$b\ge5$. A walk of length at most four would be a simple
cycle, by the minimum degree in $U$, and would separate an
inner site from $R$. Among the other faces of $H[U]$, the number of triangles is at least
\[
                      b+4(1-u+e)-2e=4+b+k-q.
\]
Each is a face of $H$ different
from $R$. Consequently
\[
             q\ge 3+k+\mathbf 1_{\{r=3\}},\qquad
             k+q\le 2r-2.
\]
Since $k+q$ is even by~\eqref{excess}, we must have
$r=4$, $k=1$, $q=5$, $t=6$ and $H=K$. Now $e=2u-2$,
and~\eqref{low} gives $u\le8$. Counting at least three
edges per inner face also gives $e\le3u-3-b$, so $u\ge6$.

There is a unique high site $x$. Put $d=\deg_U(x)$ and
$L=H[U-\{x\}]$. The low-site bound gives
\[
             2u-2-d=|E(L)|\le \tfrac32(u-2),
             \qquad \lceil u/2+1\rceil\le d\le5.
\]
At most two sites of $L$ miss $x$. Each neighbor of $x$ has
degree at most three in $L$. A nonneighbor sees at most two
neighbors of $x$, by the exclusion of $K_{2,3}$ in
Lemma~\ref{form}, and at most one other nonneighbor. Thus
$\Delta(L)\le3$. Its cycle blocks are vertex-disjoint, whence
\[
                       |E(L)|\le u-2+\lfloor(u-1)/3\rfloor .
\]
This excludes $u=8$ and also $u=6$ with $d=4$. For $u=7$
we need $d=5$ and two disjoint triangles on the six low
sites. One triangle is entirely adjacent to $x$, giving a
$K_4$.

It remains that $u=6$ and $d=5$. All five sites of $L$ see
$x$, so the common-neighbor bound gives $\Delta(L)\le2$.
Its five edges therefore form a five-cycle. Each cycle site
has one rim neighbor. Conversely every rim site sees $U$,
since a site in $H$ has degree at least three
(its degree at most doubles in $T_H$), and the quadrangle
has no chord. Give $x$ the first color. On the cycle the
residual demands are $(0,2)$ or $(1,1)$, and both occur
because the rim is mixed. These data on a single cycle block
are neither a one-coordinate hard pair nor the uniform
odd-cycle pair. Thus the cycle has a partition extending
the color at $x$. This contradicts the definition of $U$.
\end{proof}

\section{Reduction at a triangular facet}\label{marked-reduction}

We now state precisely the first finite test. For $N\ge6$ let
$\mathcal A_N$ denote the following assertion. For every prime
sphere $T'$ of order $9$ through $N$ in which every chordless
four-cycle has a one-site shore, remove the degree-four sites,
leaving quadrangles on their links. Every request at each
triangular or quadrangular face of the resulting map passes
Definition~\ref{charge}. We include in the test that the removed
sites are independent. By Lemma~\ref{form} this enumerates a
sufficient family of pieces. There is no need to show that
every tested map arises from a particular geometric splitting.

\subsection{Triangulating the boundary}
The following extension of an argument for one polygon
in~\cite{catalogue} allows a sequence of choices.

\begin{lemma}\label{fan}
Let a convex three-polytope have minimum degree at least four.
Suppose its boundary, possibly already triangulated on some
whole facets, has no nonfacial three-cycle. One can complete
the remaining polygonal facets by fans so that the result is a
prime sphere.
\end{lemma}

\begin{proof}
In a remaining polygon call a pair of nonconsecutive corners
bad if they have a common neighbor off that polygon. Two
nonconsecutive corners are not already adjacent. An edge
between them would be internal to this same facet, since the
segment minus its ends is in the relative interior of the facet.

There is a corner incident with no bad pair. If a bad pair
exists, take $a,b$ for which the shorter intervening arc has
minimum length $d$ in edges, and let $w$ be a common neighbor
off the polygon. Take a corner $v$ internal to that arc.
The edge $vw$ is absent. For $d\ge3$ it would give a shorter
bad pair by using $v$ and one of $a,b$ at distance at least
two along the arc. For $d=2$ the mandatory facial triangles
$avw,vbw$ and the polygon would exhaust the sectors at $v$,
giving degree three. By minimality $v$ forms no bad pair with
another corner of this arc. A two-edge path witnessing a bad
pair with a corner on the other open arc must meet $awb$ in
the complementary disk, and so must use $w$. This was excluded.

Fan from the chosen corner. A new three-cycle with an outside
site would give a bad pair at that corner. Those entirely
within the polygon are fan triangles. Thus we may continue
until all facets are triangulated. The order is at least six
by the minimum degree and the planar edge bound.
\end{proof}

\subsection{Deleting a site of degree three}
For a vertex $v$ of degree three in a polytope $Q$ of order
at least five, let $a,b,w$ be its neighbors and $G=abw$.
Put $Q'=\conv(V(Q)\setminus\{v\})$. In affine coordinates
based at $v$ with the three neighbors at the coordinate unit
vectors the tangent cone is the nonnegative orthant. Every
other vertex has coordinate sum greater than one by extremality.
Consequently $G$ is the full section by the sum-one plane
and
\[
               Q=Q'\cup vG,\qquad Q'\cap vG=G.
\]
Indeed every segment from $v$ to $Q'$ crosses that plane in
$G$. The remaining hull is three-dimensional. Its facets other
than $G$ are precisely the old facets whose intersections with
the retained halfspace are two-dimensional, cut down to those
intersections.

\begin{lemma}\label{restore}
A traversal of $Q'$ gives one of $Q$. End marks that are
triangular facets of $Q$ and lie on $Q'$ can be kept.
\end{lemma}

\begin{proof}
We include the conformity argument for the degree-three
operation~\cite{esc,deletion}. Let $yG$ be the cell at $G$.
The segment $vy$ meets $G$ and cannot hit a corner by
extremality. At an interior hit use the three cells around
$vy$, as for the bipyramid in Lemma~\ref{repair}. Each
lateral face of $yG$ survives on a different new cell.

Suppose the hit is on $ab$. The supporting plane of the
old facet at $vab$ contains $y$ as well, by equality at the
interior hit on $vy$. Thus $v,a,y,b$ form a convex planar
quadrilateral with crossing diagonals $vy,ab$. The pair
$vG,yG$ forms a pyramid with tip $w$. Switch its base diagonal
to $vy$. This removes the triangle $yab$, which had no outside
neighbor and cannot be a marked triangular facet of $Q$.
The other two lateral faces of $yG$ survive on distinct
cells. No other tetrahedron can use $ab$. In $Q'$ its two
incident facets are $G$ and the facet containing $yab$, and
$yG$ fills their full dihedral wedge near a relative interior
point of $ab$. All other interfaces with retained cells are
unchanged.

In either case the new cells are pairwise adjacent. Order
them to respect the two required faces of $yG$, using any
remaining freedom at a free end.
\end{proof}

\begin{proposition}\label{stacked}
If $\mathcal A_N$ holds, Theorem~\ref{marked} holds with $N$
in place of $21$.
\end{proposition}

\begin{proof}
Induct on the number of vertices of $Q$. Write $p$ for the
vertex stacked on $F$. The segment from $p$ to any vertex
off $F$ meets the relative interior of $F$, since the other
support inequalities are strict at the crossing. For a
tetrahedron $Q=xF$ this gives three cells around $px$, pairwise
adjacent, with one lateral face of $pF$ on each. This settles
the initial case.

If there is a nonfacial three-cycle of true edges, take its
section $S$ and start with the half containing $F$. The
point $p$ is strictly on that side of the plane of $S$.
Indeed join $p$ to a vertex of $S$ outside $F$. The interior
hit on $F$ is strictly on the $F$ side. Thus $p$ is still
stacked on $F$ in the first half. Moreover $S$ is still a
true-edge section after stacking, since the old edges of
$F$ are retained and the other old facets keep their supports.
Use induction on the first half with the two required marks.
Insert the second half by Lemma~\ref{splice} and induction on
that half. If the replaced cell is an end, include its required
outer face as the corresponding mark. The outer face cannot
be $S$.

Suppose next that $v$ has degree three in $Q$. Use the notation
of Lemma~\ref{restore}. If $v$ is off $F$, the relative
interior of $F$ is strictly on the $Q'$ side of $G$. The
crossing of $pv$ with $F$ puts $p$ strictly on that same side.
It remains stacked on $F$ in $Q'$. Apply induction there and
restore $v$ in the enlarged solid by Lemma~\ref{restore}.
Indeed $v$ still has degree three there and the two marks are
true triangular facets disjoint from $v$.

If $v$ belongs to $F$, take $F=avw$. The interior hit of $pb$
on $avw$ is strictly on the $v$ side of $G$, so $p$ is
strictly beyond $G$. The plane of $F$ meets $Q'$ only in
$aw$. All other facet inequalities of $Q'$ except that of $G$
hold strictly at $p$. We can therefore apply induction with
$p$ stacked on $G$. The remaining cells are
\[
                            pavb,\quad pvwb,
\]
since the exchange across $avw$ replaces $vabw,pavw$ by
$pabw,pavb,pvwb$. The last two cells meet $Q'\cup pG$ along
the exposed triangles $pab,pbw$, respectively. This also
follows from the exchange and their intersections $ab,bw$
with $Q'$.

If the marks are $pav,pvw$, place the two new cells at the
two ends, using the smaller traversal from $pab$ to $pbw$
between them. If one mark is $paw$, start with the new cell
owning the other mark, proceed to the second new cell and
enter the smaller traversal through its contact with that
cell. Use $paw$ as the final mark.

There remains the case of minimum degree four and no
nonfacial three-cycle of true edges. Apply Lemma~\ref{fan}
and open the resulting prime sphere at $F$. The far surface
from $p$ consists of precisely the triangles of this disk.
Every final piece is covered by Lemma~\ref{small} or by
Lemma~\ref{form} and $\mathcal A_N$. Proposition~\ref{disk}
now gives a traversal with the prescribed end faces.
\end{proof}

The last argument also proves Theorem~\ref{pieces-main}
subject to $\mathcal A_{21}$, by using Theorem~\ref{sparse}
for the pieces with few triangles. If the boundary is a
tetrahedron use the initial case directly. A five-site
triangulated sphere always has a nonfacial three-cycle.
Lemma~\ref{splice} then gives the corresponding assertion
for attachments.

\section{A free choice of apex}\label{unmarked}

There is an extra issue without a triangular opening. A hull
vertex used as apex has a polygonal link, and even a known
traversal on a subdivided sphere may use triangles in facets
through that vertex. We give an unbounded sufficient condition
by choosing an apex in a leaf of the tree of pieces. We then
describe the second finite test.

\begin{samepage}
\begin{proposition}\label{leaf}
Suppose a simplicial three-polytope has prime boundary sphere
$S$, with a four-cycle splitting in which the pieces other
than a chosen leaf pass all their quadrangular requests.
Five-site pieces are allowed under Lemma~\ref{small}. A sole
piece counts as a leaf. The polytope has a traversal if the
chosen leaf is a square pyramid or the triangle-adjacency
dual of its augmented sphere has a Hamiltonian cycle.
\end{proposition}
\end{samepage}

\begin{proof}
A leaf has one quadrangle if a cut was made, and otherwise
none. In the square pyramid choose its fifth vertex as apex.
The whole far surface is the disk on the other side of the
quadrangle. Use a single visit there.

In the other case the cycle separates the sites of the augmented
sphere into red and blue, one color on either side, with the
mixed edges precisely those crossed by the cycle. The subgraph
of monochromatic edges is a forest by the region argument of
Lemma~\ref{rank}. There is one monochromatic side per triangle,
or $n-2$ monochromatic edges in total for $n$ sites. Each color
therefore induces a tree. Neither tree is a singleton, since
there is a triangle missing any given vertex and every triangle
is mixed.

If there is no quadrangle take any tree leaf $p$. Otherwise
write $x$ for the new site in the quadrangle. We claim that
there is a tree leaf $p$ off $x$ and its four neighbors.
Suppose the contrary and let $x$ be red. Its red degree is
one or two, since no triangle is red. In the first case the
only possible red leaves are $x$ and its red neighbor, so
the red tree is just that edge. All sites off $x$ and its
neighbors are blue and have at least four blue neighbors by
Lemma~\ref{form}. This would require at least four leaves in
the blue tree, with only three possible locations. In the
second case the two red neighbors of $x$ would have to be
the two leaves, exhausting the red tree together with $x$.
An outside blue site has at least three blue neighbors, but
there are only two possible locations for blue leaves. These
contradictions prove the claim.

Exactly one edge at $p$ does not change color. Thus the
triangles at $p$ form one interval of the cycle. Delete that
interval and cone all remaining ordinary triangles from $p$.
The site $p$ is an original vertex, and its entire star in $S$
agrees with the one in the augmented sphere. When $x$ is present,
the cycle visits its four sectors in one path or two disjoint
paths, counting the two contacts with the deleted interval
when applicable. Indeed, the sectors form a four-cycle and
each has only one edge going out. The resulting pairs are
noncrossing. Substitute the disk on the far side of the cut
with these contacts. This gives a traversal.
\end{proof}

\subsection{Choosing an apex for the boundary triangulation}
For a vertex $p$ let $I(p)$ consist of all other vertices
sharing no facet with $p$.

\begin{lemma}\label{point}
Suppose the true graph of $P$ has minimum degree at least
four and no nonfacial three-cycle. There is a choice of $p$
and a prime boundary triangulation $S$ in which every facet
through $p$ is triangulated by a fan at $p$.
\end{lemma}

\begin{proof}
Choose $p$ with $I(p)$ empty or connected in the true graph,
using~\cite[Theorem~1.2]{noncofacial} with the whole vertex
set. Fan from $p$ on all incident facets. The complementary
disk has interior sites exactly $I(p)$, and its rim consists
of the neighbors of $p$ after these fans. Any new nonfacial
three-cycle would contain $p$ and use a chord between two
nonconsecutive rim sites. By connectedness one side of the
chord has no interior sites. Triangulate any remaining
polygons on that side provisionally. There is an ear with tip
strictly on the rim arc of this side. For a triangle use its
third vertex, and otherwise use the two nonadjacent ears of
a polygon triangulation, which cannot both lie at the ends
of one side. Its tip has just two disk neighbors and $p$,
contrary to minimum degree four. Hence the fans are safe.
Complete the other facets by Lemma~\ref{fan}.
\end{proof}

\subsection{The second test}
For a prime sphere $T$ and a distinguished site $p$ of degree at
least five, assume that
\begin{equation}\label{point-test}
 \text{every chordless four-cycle with both shores of size
 at least two contains $p$.}
\end{equation}
Delete $p$ and mark its link as the outside of the remaining
disk. Replace each degree-four site off the rim in this disk
(degree measured in $T$) by a quadrangle on its link.

This operation is well defined. Indeed, adjacent eligible
sites $u,v$ would have links $a,v,b,c$ and $a,u,b,d$ up to
reversal, with $c\ne d$ by chordlessness of the links. Their
stars form a disk bounded by $acbd$ separating $u,v$ from $p$.
This ring has no chord by primeness. The shore at $p$ has a
second site, since $p$ has at least five neighbors and sees
neither $u$ nor $v$. This contradicts~\eqref{point-test}.

An \emph{expansion} replaces every such quadrangle by a
triangulated disk on that chordless rim with at least one
interior site, retaining the star at $p$. We require a prime
sphere $S$ after the replacements. Taking four sectors with
one interior site is the default at each quadrangle. We may
also enumerate a superset of the expansions.

For $N\ge6$ define $\mathcal B_N$ as follows. For every pair
$(T,p)$ as in~\eqref{point-test} of order at most $N$, one
of the following certificates must exist.
\begin{enumerate}
\item A coloring of the disk with the quadrangles in place,
with exactly two changes on its rim and a forest of
monochromatic edges.
\item For every expansion $S$ of order at most $N$, an
alternative apex certificate as defined below.
\end{enumerate}

Let $D$ be any set of edges of $S$ subject to both rules
\begin{align}
 &ab\notin D\quad\text{whenever }pab\text{ is a triangle of }S,
                                                   \label{protect}\\
 &\deg_D(v)\le\deg_S(v)-4\quad\text{for every }v. \label{caps}
\end{align}
For a candidate apex $v$ let $C(v,D)$ be the smallest set of
triangles containing the triangles at $v$ and closed under
crossing edges of $D$. An alternative apex certificate
establishes that for every such $D$ there exists $v$ for
which the triangles outside $C(v,D)$ admit a nonempty
spanning path across shared sides.

\begin{lemma}\label{other}
If $S$ is obtained as in Lemma~\ref{point}, the alternative
apex certificate implies a traversal of $P$.
\end{lemma}

\begin{proof}
Use for $D$ exactly the added diagonals. Rule~\eqref{protect}
holds by the fans at $p$ and~\eqref{caps} by the minimum true
degree. The closure $C(v,D)$ consists of precisely the
triangles on true facets through $v$. No added diagonal
crosses between facets. In each polygon all its triangles
are connected across the added diagonals. Coning the
complementary path from $v$ is therefore a traversal, by
Section~\ref{geometry}.
\end{proof}

\begin{lemma}\label{tree}
An alternative apex certificate can be verified by the
following branching rule. Record a set $K$ of known deletions
and a disjoint set $J$ of edges retained. Start with both sets
empty. At a node exhibit $v$ and a path outside $C(v,K)$ as
above. List in any order all edges $e$ between this closed
set and its complement which are outside $K\cup J$ and for
which $K\cup\{e\}$ satisfies~\eqref{protect} and~\eqref{caps}.
Supply a child for each listed edge, adding that edge to $K$
and the earlier entries of the list to $J$. A finite tree
satisfying these conditions suffices.
\end{lemma}

\begin{proof}
Take any permitted $D$ containing $K$ and avoiding $J$.
If $D$ contains a listed edge, follow the first one on the
list. Otherwise no edge of $D$ leaves $C(v,K)$, since each
of the rules on $D$ is inherited by subsets. Thus
$C(v,D)=C(v,K)$ and the exhibited path works. The assertion
follows by induction up the tree.
\end{proof}

\begin{proposition}\label{combined}
If $\mathcal A_N$ and $\mathcal B_N$ hold, every convex
three-polytope of order at most $N$ admits a traversal.
\end{proposition}

\begin{proof}
Induct on the order of $P$, starting with a single
tetrahedron. At a true triangular section use induction on
one side and Lemma~\ref{splice} with Proposition~\ref{stacked}
on the other. Use Lemma~\ref{restore} at a vertex of degree
three. For the remaining case take $p,S$ from
Lemma~\ref{point}.

If the degree of $p$ in $S$ is four, consider the whole
opposite disk with its rim capped by an empty quadrangle.
All its requests are available by $\mathcal A_N$,
Lemma~\ref{form} and Proposition~\ref{disk}. Use just one
visit. The order bound here counts the cap center as $p$.

Otherwise cut along separating four-cycles avoiding $p$ in
the retained piece, always keeping the side containing $p$.
Represent the other side by a quadrangle as before. When
no such cut remains, call the retained map $H_0$. The
neighbors of $p$ and all triangles at $p$ remain, so $H_0$
has at least six sites. Fill each quadrangle with a new
degree-four site, obtaining a prime sphere $T$ of order
at most $|V(S)|$. We check~\eqref{point-test}.

For opposite corners of a quadrangle the only possible
additional common neighbor in $H_0$ is $p$. Otherwise the
three four-cycles of the associated $K_{2,3}$ all avoid
$p$ and one separates in $H_0$. As in Lemma~\ref{form}, no
chordless four-cycle containing a new site avoids $p$.
A chordless four-cycle on old sites avoiding $p$ had an
empty shore in $H_0$, now occupied by a single site. This
proves~\eqref{point-test}. The new sites are precisely the
degree-four sites off the rim and distinct from $p$. Indeed
an old such site would have a chordless link avoiding $p$.
If it had a new neighbor this would give the excluded cycle
through a new site. Otherwise its link would already separate
it from $p$ in $H_0$.

Now apply $\mathcal B_N$. In the first case, regard the
rim as one outside face of degree two in the mixed dual.
The region argument and the joining of circuits in
Lemmas~\ref{rank} and~\ref{lift} apply unchanged. Each
quadrangle represents a disk with all eight requests available
by $\mathcal A_N$ and Proposition~\ref{disk}. The resulting
path covers the actual far surface after the local substitutions.
In the second case the original $S$ is among the expansions,
so Lemma~\ref{other} applies.
\end{proof}

\section{The finite calculations}\label{counts}

\begin{proposition}\label{computed}
The assertions $\mathcal A_{21}$ and $\mathcal B_{21}$ hold.
\end{proposition}

We give the computer-assisted proof, including the selection
of the input maps and the tests of sufficiency. Tables
\ref{table-a} and~\ref{table-b} summarize the calculation.
The source, exact count file, remaining coloring certificates
and reproduction commands are in~\cite{data}.

\begin{proof}
Use \texttt{plantri} version 5.8~\cite{plantri} with option
\texttt{-c4} to generate the four-connected triangulations of
each order from $6$ through $21$, up to isomorphism including
reflections. For order $21$ we concatenate the $64$ disjoint
residue classes generated with the additional arguments
\texttt{0/64} through \texttt{63/64}. We use the completeness
of the generator and its division into classes.
All the tests are invariant under a simultaneous reflection
of the map and the requested connections. We make no further
identification of the sites or requests within a map.

\smallskip
\noindent\emph{Selection.}
For each nonadjacent pair $a,c$, examine the nonadjacent
pairs $b,d$ of their common neighbors. These give exactly
the chordless four-cycles, allowing repetitions. Such a cycle
cannot have an empty shore in a triangulation. A shore has
one site if and only if there is a degree-four site adjacent
to all four corners. In one direction this follows by
triangulating that shore. In the other direction the four
neighbors in the link must be in the ring order by
chordlessness. Their four triangles at the site fill one
side.

For those cycles without a one-site shore intersect the sets
of their four corners, starting with all sites. Retain the
whole map for $\mathcal A_{21}$ when the intersection is
unchanged and the order is at least eight. Order eight yields
no such map. In every map take as possible distinguished
sites for $\mathcal B_{21}$ all sites of degree at least five
in the intersection. The selection can stop early when no
such site remains and the intersection is proper. These
tests are implemented in \texttt{scan.cpp}. The emitted
records use the original site labels and rotations.

\smallskip
\noindent\emph{Openings.}
For $\mathcal A_{21}$ check independence of the degree-four
sites and replace their stars by quadrangles. If there are
$s$ such sites, the number of ordinary triangles is
$2n-4-4s$. At each triangle test its three choices of two
sides. At each quadrangle test the six single visits and both
double visits. A depth-first search in \texttt{openings.cpp}
assigns two colors, fixing the first by symmetry. On assigning
a site, join it to each earlier neighbor of its color. Each
edge whose ends are already in the same component increases
the cycle rank by one. Undo the joins on returning from a
branch.

First use only forests. The checker recomputes their connected
components from the recorded colors and verifies the tree
edge counts. It checks each required rim pattern, including
the separation of the diagonal ends for a double visit.
Lemma~\ref{rank} certifies these requests.

For every remaining request search again allowing rank one
or two. Store at most one coloring for any given set of
omissions. At order $21$, if the resulting list fails the
charging test below, \texttt{third.py} also tries all two-colorings
with the prescribed rim colors to supply witnesses with three
omissions. The searches only supply candidates. The separate
checker \texttt{repair.py} reads
the rotation, opening, request and colors. It reconstructs
the mixed dual, splitting the opening for double requests,
and tests both requirements of Definition~\ref{witness}
directly. Discard a witness if any one of its omissions has
no candidate side. To check Definition~\ref{charge}, perform
the following recursion for each possible choice of the extra
eligible corner, or just once at a triangular opening.
\begin{enumerate}
\item Initialize $B$ with all the omissions which occur
as singletons. Any blocking set contains them.
\item Test the existence of an admissible charge on $E_B$.
Try both ends of each edge subject to the two rules, allowing
an immediate rejection when the number of edges exceeds twice
the number of eligible sites. If no charge exists, close this
branch. Any charge for a larger set would restrict to one
here.
\item Otherwise take a witness with omission set $M$ disjoint
from $B$. If there is none, report failure. If one exists,
continue on $B\cup\{f\}$ for every $f\in M$. A blocking set
extending $B$ must contain one of these choices.
\end{enumerate}
Each list passed. The checker emits the sublist used and
repeats the verification on that sublist alone. Thus no
negative decision of a coloring search is used.

\begin{table}[htbp]
\caption{Opening tests. The numbers of requests at triangles
and quadrangles are $A_3,A_4$. Of the $r_3+r_4$ requests
sent to the repair checker, $m$ use a witness with at least
two omissions.}
\label{table-a}
\centering
\small
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$n$ & Spheres & Pieces & $A_3$ & $A_4$ & $r_3$ & $r_4$ & $m$\\
\midrule
6 & 1 & 0 & 0 & 0 & 0 & 0 & 0\\
7 & 1 & 0 & 0 & 0 & 0 & 0 & 0\\
8 & 2 & 0 & 0 & 0 & 0 & 0 & 0\\
9 & 4 & 1 & 6 & 24 & 0 & 0 & 0\\
10 & 10 & 2 & 36 & 40 & 0 & 0 & 0\\
11 & 25 & 3 & 54 & 72 & 0 & 0 & 0\\
12 & 87 & 10 & 264 & 224 & 0 & 0 & 0\\
13 & 313 & 28 & 756 & 728 & 0 & 3 & 2\\
14 & 1\,357 & 98 & 3\,048 & 2\,672 & 0 & 7 & 0\\
15 & 6\,244 & 379 & 13\,074 & 10\,992 & 0 & 13 & 1\\
16 & 30\,926 & 1\,604 & 61\,152 & 49\,056 & 0 & 21 & 1\\
17 & 158\,428 & 7\,120 & 296\,436 & 229\,576 & 0 & 47 & 1\\
18 & 836\,749 & 32\,914 & 1\,488\,552 & 1\,114\,128 & 2 & 96 & 1\\
19 & 4\,504\,607 & 155\,828 & 7\,599\,648 & 5\,529\,872 & 6 & 248 & 4\\
20 & 24\,649\,284 & 751\,903 & 39\,342\,372 & 27\,908\,768 & 49 & 691 & 13\\
21 & 136\,610\,879 & 3\,679\,836 & 205\,545\,048 & 142\,637\,504 & 130 & 2\,248 & 25\\
\bottomrule
\end{tabular}
\end{table}

\smallskip
\noindent\emph{Pointed disks.}
For $\mathcal B_{21}$ search first for any legal pair of rim
changes with a forest. Independently check a returned coloring
by counting changes around the link and peeling vertices of
degree at most one to exhaustion in each color class. For
the remaining pairs $(T,p)$, apply the second test. The first
such pairs have order $16$. At most five extra sites in all
can therefore be inserted.

To fill a hole with $1+j$ interior sites, complete its disk on
the other side by a single degree-four site. This gives a
prime sphere of order $6+j$. Indeed no new nonfacial triangle
can arise at the added site because the rim has no chord.
Conversely, puncture the prime spheres of this order at every
degree-four site and allow all eight identifications of its
link with the ordered hole. For $j=0,\ldots,5$ this yields
respectively
\[
                          1,\ 2,\ 6,\ 22,\ 91,\ 408
\]
disk lists after relabeling the interior sites in discovery
order and suppressing identical lists of triangles. Only
identical lists are suppressed, so uniqueness of the
relabeling is immaterial. The program \texttt{expand.cpp}
tries the Cartesian products of these lists over all
distributions of at most $21-n$ extra sites. The default
patch is included for every hole.

For each expansion the path search proposes a tree as in
Lemma~\ref{tree}. It favors an apex with few remaining
boundary choices. It can abandon a trial path after a fixed
number of steps. Such a limit cannot certify any branch.
A second implementation in \texttt{proof.hpp} takes the
expanded triangles and the proposed tree. It recomputes
closures by face adjacency across the listed diagonals,
verifies the path as an exact ordering of the complement,
checks all adjacencies and reconstructs every required child
from~\eqref{protect} and~\eqref{caps}. It checks distinctness
as well as the number of the children. All trees were accepted.

\begin{table}[htbp]
\caption{Pointed tests. The third column counts pairs
$(T,p)$ referred for expansion. The fourth counts individual
trees, one per expanded input. The last columns give the sum
and maximum of their numbers of nodes.}
\label{table-b}
\centering
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$n$ & Points & Referred & Expansions & Nodes & Largest\\
\midrule
6 & 0 & 0 & 0 & 0 & 0\\
7 & 2 & 0 & 0 & 0 & 0\\
8 & 6 & 0 & 0 & 0 & 0\\
9 & 13 & 0 & 0 & 0 & 0\\
10 & 31 & 0 & 0 & 0 & 0\\
11 & 65 & 0 & 0 & 0 & 0\\
12 & 218 & 0 & 0 & 0 & 0\\
13 & 687 & 0 & 0 & 0 & 0\\
14 & 2\,699 & 0 & 0 & 0 & 0\\
15 & 11\,302 & 0 & 0 & 0 & 0\\
16 & 51\,038 & 5 & 4\,210 & 11\,530 & 17\\
17 & 238\,974 & 28 & 5\,026 & 14\,231 & 39\\
18 & 1\,155\,543 & 210 & 11\,170 & 31\,728 & 28\\
19 & 5\,697\,083 & 1\,329 & 20\,069 & 60\,872 & 37\\
20 & 28\,547\,554 & 8\,183 & 34\,711 & 125\,750 & 53\\
21 & 144\,815\,205 & 47\,850 & 47\,850 & 203\,160 & 72\\
\bottomrule
\end{tabular}
\end{table}

\begin{samepage}
The sphere counts agree with~\cite{oeis}. The programs agree
on the counts of emitted pieces and pointed disks. Separate
checks confirm the face counts and match each remaining
request to its certificate. This completes the two tests.\qedhere\par
\end{samepage}
\end{proof}

\subsection{A limitation of the two charging rules}

The distinction between charges and actual drawings can already
be seen at the last order of the calculation.

\begin{proposition}\label{threshold}
For the test $\mathcal A_N$ with precisely the two rules in
Definition~\ref{charge}, witnesses with at most two omissions
suffice through order $20$. Through order $21$ three suffice
and two do not. There is a request establishing this lower
bound for which five witnesses with just one omission each
suffice geometrically.
\end{proposition}

\begin{proof}
The upper bounds follow from the searches in
Proposition~\ref{computed}. For the lower bound consider the
following rotation system. Number sites from $0$ to $20$,
writing $\mathtt{a}$ for $0$, $\mathtt{b}$ for $1$, and so
on. Read the rows from left to right, then from top to bottom.
\[
\begin{array}{llll}
\mathtt{bcdefg}&\mathtt{aghijklc}&\mathtt{abld}&\mathtt{aclmnope}\\
\mathtt{adpqf}&\mathtt{aeqrg}&\mathtt{afrhb}&\mathtt{bgrsi}\\
\mathtt{bhspotj}&\mathtt{bituk}&\mathtt{bjuml}&\mathtt{bkmdc}\\
\mathtt{dlkun}&\mathtt{dmuto}&\mathtt{dntip}&\mathtt{doisqe}\\
\mathtt{epsrf}&\mathtt{fqshg}&\mathtt{hrqpi}&\mathtt{ionuj}\\
\mathtt{jtnmk}&&&
\end{array}
\]
The rotations give a triangulated sphere with every three-cycle
facial. The only chordless four-cycle is the link of site $2$.
Remove that site and open its quadrangle $(0,1,11,3)$,
requesting the two sides at $11$. Number the ordinary triangles
from zero by scanning the sites in increasing order, and at
each site scanning the consecutive pairs in its listed rotation,
including the last-first pair. Retain a triangle only at its
smallest site, skipping those incident with $2$.

With $0,1,3$ red and $11$ blue there are $2^{16}$ colorings.
For each, count monochromatic faces, test that no two are
adjacent and test connectivity on the remaining faces across
mixed edges. Among the colorings with at most two omissions
there are $146$ witnesses with $54$ distinct omission sets.
Each set meets
\[
 B=\{14,15,17,18,20,21,25,26,28,29,31,32,33\}.
\]
Allow corner $11$ to receive charges. Each site from $4$ through $19$ pays for its two sides
to the indicated neighbors, again in row order.
\[
\begin{array}{rrrr}
(15,16)&(4,16)&(5,17)&(6,17)\\
(7,18)&(19,20)&(9,20)&(10,12)\\
(10,20)&(12,20)&(13,19)&(8,18)\\
(15,18)&(5,16)&(7,17)&(13,20)
\end{array}
\]
These are exactly the $32$ sides of $E_B$, each charged once
and each pair consecutive at the paying site. This blocks
every collection under the two rules, restricting $B$ and
the charges to the omissions in use if necessary.

On the other hand, singleton omission sets with entries
$15,17,18,20,33$ occur for the following red sets, written
as the integers $\sum_{i\text{ red}}2^i$ in the same order.
\[
           2002955,\quad1675403,\quad1871915,\quad
           1806347,\quad1609899 .
\]
Simultaneous failure of the five witnesses would require
$14$ failed sides on eight sites. Lemma~\ref{induced} allows
only $13$. The small independent program \texttt{threshold.py}
in~\cite{data} checks the rotations, the exhaustive count,
the blocking and payment data, and the five witnesses.
\end{proof}

\begin{proof}[Proofs of the main results]
Set $N=21$. By Proposition~\ref{computed} both tests hold.
We obtain Theorems~\ref{marked} and~\ref{finite} from
Propositions~\ref{stacked} and~\ref{combined}, respectively. Apply
Lemma~\ref{splice} for Corollary~\ref{grow}. The argument
following Proposition~\ref{stacked} proves
Theorem~\ref{pieces-main}.
\end{proof}

\section{An insertion with two visits}\label{example}

We give an example in which the required visits are impossible
in the original cone with its specified facet triangulation.
The example also illustrates how a change confined to a polygon
can affect which of two pairings is possible.

Number a four-sided rim in the cyclic order $3,9,10,4$.
Take the following triangles in the disk, indexed from $0$
to $17$ in row order.
\[
\begin{array}{llll}
(0,1,2)&(0,2,3)&(0,3,4)&(0,4,5)\\
(0,5,1)&(1,5,6)&(1,6,7)&(1,7,2)\\
(2,7,8)&(2,8,3)&(3,8,9)&(4,10,5)\\
(5,10,6)&(6,10,11)&(6,11,7)&(7,11,8)\\
(8,11,9)&(9,11,10)&&
\end{array}
\]
A band between this rim and $F=(12,13,14)$ consists of
the following triangles in cyclic order, indexed separately
from $0$ to $6$.
\[
\begin{array}{llll}
(3,12,13)&(3,9,13)&(9,13,14)&(9,10,14)\\
(10,14,12)&(10,4,12)&(4,3,12)&
\end{array}
\]
Take $p=15$ as cone vertex. Triangles $0,1$ of the inner
disk triangulate one quadrilateral facet by diagonal $(0,2)$.
In the following band order the two intervals join sides $3,0$ and $1,2$ of the inner disk, respectively.
\[
                0,\ 6,\ \ldots,\ 1,\ 2,\ 3,\ \ldots,\ 5,\ 4.
\]

\begin{table}[ht]
\centering
\caption{Orders for the inner cone, before exchanges involving
a true edge. Each single path is directed from the first
specified side and each double path is counted with the
specified pairs in order.}
\label{ex-counts}
\begin{tabular}{@{}lrrrrrrcc@{}}
\toprule
Diagonal & $30$ & $13$ & $23$ & $02$ & $12$ & $01$ &
 $01\mid23$ & $30\mid12$\\
\midrule
$(0,2)$ & 0 & 6 & 4 & 6 & 0 & 4 & 10 & 0\\
$(1,3)$ & 4 & 4 & 2 & 2 & 2 & 0 & 4 & 2\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{ex-counts} gives the counts for both diagonals.
They can be computed as follows. Start at the triangle owning
the first side. Recursively visit an unvisited neighbor. At
the prescribed end of a path, test exhaustion if this is the
last path. Otherwise restart at the triangle owning the third
side if it is still available. This enumerates every order
once. In particular the required pair of visits cannot be
made with the original cones. The other diagonal alone permits
two orders.

Here is a different solution from the repair criterion. Color
$0,2,3,6,10,11$ red and the other sites of the inner disk
blue. The paths on the mixed sides give the following triangle
orders.
\[
\begin{aligned}
 &2,\ 3,\ 4,\ 0,\ 7,\ 8,\ 9,\ 10,\\
 &17,\ 16,\ 15,\ 14,\ 6,\ 5,\ 12,\ 11.
\end{aligned}
\]
The omissions are $1$ and $13$. At visit $0$ use the pair
\[
                      (0,1,3,p),\quad(1,2,3,p)
\]
with the other facet diagonal. At visit $17$ replace two cones
by three tetrahedra around the new edge $(6,9)$, in the order
\[
            (6,9,10,p),\quad (6,9,10,11),\quad (6,9,11,p).
\]
The two visits now have nine and ten cells. In the host
\[
        (12,13,p,16),\quad (12,13,14,p),\quad(12,14,p,17)
\]
replace the middle cell by the band and visits just described.
This gives $28$ tetrahedra in order.

The file \texttt{example.json} in~\cite{data} gives positive
homogeneous integer representatives of all $18$ points, together
with the input triangles and the path. A weighted barycentric
drawing and integration of the face planes give the coordinates
before the last two stackings, as in~\cite{parallel,rote},
with zero weight on $(0,2)$. An independent rational check
enumerates supporting planes from triples and tests extremality
at every site, the separating section, each of the two
exchanges and the two intervening contacts. It finds $31$
facets of the final hull, just one quadrilateral.

For each pair of distinct tetrahedra $U,V$ the check finds
planes weakly separating them, with at least one strict
inequality at every vertex outside their common set. This
suffices by summing consistently oriented affine forms to
expose the intersection. The boundary triangles tile the
computed facets, and the sum of the tetrahedral volumes
equals the cone sum over this boundary from one vertex.
A closed subset of the solid with this volume and these
intersections covers it. All consecutive intersections are
triangular faces. These tests use the actual coordinates.
The zero entries of Table~\ref{ex-counts} concern only the
indicated local cones.

\section{Verification and limitations}

The finite tests are sufficient conditions on abstract maps.
They do not enumerate coordinate types. The charge argument
is valid simultaneously for every drawing coming from the
original geometry. The deletion trees allow sets of diagonals
that need not occur in any polytope. The number of maps of
each order, the counts at each stage and digests of the
emitted records are given in~\cite{data}. As a separate
check on selection, at orders $6$ through $14$ the program
\texttt{crosscheck.py} tries every four-site subset and tests
separation by deleting the sites. It reproduces the selected
maps and the counts of distinguished vertices on all $1800$
spheres. This check uses a second representation of the
\texttt{plantri} output. At order $16$ we also compared all
emitted records with the result of splitting the generation
into $64$ classes. The multisets agree after canonically
relabeling the rotations and keeping track of the distinguished
site where applicable. At order $21$ the same relabeling
finds no duplicate among the $3\,679\,836$ spheres selected
for the opening test.

Altogether the calculation uses $166\,798\,917$ spheres.
Of $431\,834\,102$ opening requests, $3561$ went to the repair
checker. Their coloring lists in~\cite{data} can be checked
without generating the spheres. The programs also regenerate
and check the direct forest witnesses. They verify a decision
tree separately for each of the $123\,036$ expanded inputs.

We formalize three steps in Lean~4. In \texttt{AngularCharges}
we bound the number of successive pairs of sectors with large
angle sum at a site. Given a branching certificate and cyclic
sector data, \texttt{RepairChoices} supplies a choice that
permits all its repairs simultaneously. The third file,
\texttt{BoundarySearch}, proves the decision-tree rule and derives a
Hamiltonian mesh in real three-space from the tree, the
triangulated boundary with its supports, and the incidence
and connectivity conditions on the facet diagonals. The last
step uses the supported-cone theorem of~\cite{surface}. The
formal proofs do not supply the input maps from an arbitrary
polytope, formalize the full splitting and geometric exchange
arguments, or check the enumeration.

The central unresolved question for this method is whether
one can always meet the requests at an arbitrarily large
final piece, or enlarge the set of local replacements to
avoid a failed request. In addition one needs a way to start
without prescribed ends. The second test uses the order
bound in its expansion step. Failure of either test would
not exclude tetrahedralizations of other kinds. Problem~29
in its full generality remains open.

\subsection*{Contributions}
Nazeeh Abdul-Hadi designed the research framework, selected
the problem and directed the investigation of exact geometry,
marked gluing and verification. OpenAI Codex contributed to
the mathematical discovery, proofs, computation, Lean
formalization and preparation of the manuscript. Separate
Codex readings were internal checks.

\end{document}